\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,hmargin=1.02in,top=0.93in,bottom=0.92in]{geometry}
\usepackage{flafter}
\usepackage{xcolor}
\definecolor{linkcolor}{HTML}{174B5B}

\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\ran}{ran}
\newcommand{\Stoq}{\mathsf{StoqMA}}
\newcommand{\MA}{\mathsf{MA}}
\newcommand{\Hil}{\mathcal H}
\newcommand{\Id}{\mathrm I}
\newcommand{\topval}{\lambda_{\max}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\allowdisplaybreaks[1]

\title{Pure unweighted PXP ground-energy estimation\\is StoqMA-complete}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{December 1, 2026}

\begin{document}
\maketitle

\begin{abstract}
The PXP Hamiltonian on a graph flips a qubit at a vertex only when
all neighboring vertices are unoccupied. We prove that, on explicit
simple graphs with \(n\) vertices, its ground-energy threshold problem
is \(\Stoq\)-complete even with unit flip strengths, zero diagonal,
and a threshold separation of at least \(1/n\) for the energy per
vertex. The ground energy is the same in the independent-set
subspace and on the full Hilbert space.

%The reduction starts from Transverse Vertex Cover. Two hypercubes joined at their empty configuration encode each logical qubit. A weakly driven coordinate simulates a logical diagonal term and tests conflicts between modules. Quantitative bounds on its occupation give a polynomial-size reduction, and a clique substitution implements integer flip weights exactly.
\end{abstract}

\noindent {\bf Use of AI}: The author discovered various parts of the proofs using Codex.

\section{Introduction}\label{sec:statement}

Let \(G=(V,E)\) be a finite simple graph with \(n=\abs V\ge1\),
given by its vertex and edge lists. An independent set is a subset
of \(V\) that contains no pair of adjacent vertices. The configuration
graph has one vertex for each independent set of \(G\), with an edge
whenever one set is obtained from the other by adding a single vertex.
Write \(A_G\) for the adjacency matrix of this configuration graph and
\(\topval\) for the largest eigenvalue. The zero diagonal and the row
sum bound of \(n\) give \(0\le \topval(A_G)\le n\).

The pure, unweighted PXP Hamiltonian \(H_{\rm PXP}(G)\) acts on
one qubit per vertex. Its orthonormal basis is indexed by the subsets
\(I\subseteq V\) of occupied vertices. Toggling the occupation of a
vertex is allowed when all its neighbors are unoccupied. Each allowed
flip gives a matrix entry of \(-1\), and every other entry, including
the diagonal, is zero. An allowed flip from an independent set yields
another independent set. Thus the span \(\Hil_G\) of the independent-set
basis states, called the blockade subspace, is invariant. The
restriction of \(H_{\rm PXP}(G)\) to \(\Hil_G\) is \(-A_G\), so its
ground energy, the least eigenvalue, is \(-\topval(A_G)\).

\begin{theorem}[Pure unweighted PXP]\label{thm:main}
Given \(G\) and binary-encoded rational thresholds \(0\le s<c\le1\) with
\(c-s\ge 1/n\), the promise problem
\[
   \text{\rm YES: }\quad \topval(A_G)/n\ge c,
   \qquad
   \text{\rm NO: }\quad \topval(A_G)/n\le s
\]
is \(\Stoq\)-complete under deterministic polynomial-time many-one
reductions. Equivalently, distinguishing PXP ground energy per
vertex at most \(-c\) from ground energy per vertex at least
\(-s\) is \(\Stoq\)-complete. The ground energy is the same on
\(\Hil_G\) and on the full \(n\)-qubit Hilbert space.
\end{theorem}

An estimate of \(\topval(A_G)/n\) with additive error strictly less
than \((c-s)/2\) decides the promise by comparison with \((c+s)/2\).
The promise concerns the two input thresholds, whose separation
in total energy units is \(n(c-s)\ge1\). The verifier in
Section~\ref{sec:membership} works for any fixed inverse-polynomial
lower bound on \(c-s\) in the input length.

For a single edge \(vw\), the configuration graph is the path
\(\{v\},\varnothing,\{w\}\). In that order its adjacency matrix
has ones immediately above and below the diagonal, with
characteristic polynomial \(\lambda(\lambda^2-2)\).
The largest eigenvalue is \(\sqrt2\), so the PXP ground energy
per vertex is \(-\sqrt2/2\). In the full space the remaining state
\(\{v,w\}\) is frozen and contributes a zero eigenvalue.

In an array of Rydberg atoms, one excitation can shift its
neighbors' transition frequencies far enough to suppress a second
excitation. The ideal blockade rule turns this suppression into a
pairwise exclusion. Such exclusion also occurs in one-dimensional
hard-boson models \cite{fss}. With zero detuning and nearest-neighbor
blockade, the drive at an interior site of a chain is proportional to
\(P_{i-1}X_iP_{i+1}\), where \(X_i\) flips site \(i\) and
\(P=\ket0\!\bra0\) projects onto the unoccupied state.
This form gives the PXP model its name. Experiments on Rydberg
chains and the subsequent study of quantum many-body scars
motivated the analysis of these constrained dynamics
\cite{bernien,turner}.

Pichler et al.\ proposed using interacting Rydberg arrays with a
detuning term to encode maximum independent sets in the ground state,
and Ebadi et al.\ studied this approach experimentally
\cite{pichler,ebadi}. For the pure PXP model, Zhao et al.\ described
quantum evolution on the independent-set configuration graph
\cite{zhao}. In graph-theoretic terms, this is the simplex graph
of the complement of \(G\), since its vertices are all cliques
of that complement, including the empty clique \cite{bandelt}.
Theorem~\ref{thm:main} classifies the problem of estimating its
largest adjacency eigenvalue from \(G\).

Parekh, Rayudu, and Thompson proved \(\Stoq\)-hardness of
Transverse Vertex Cover even on graphs of maximum degree three
\cite[Theorem~7]{prt}. Complementing the cover bits turns each
vertex cover into an independent set. In this basis the objective
is a weighted PXP Hamiltonian plus diagonal terms acting on
individual qubits, up to a scalar shift. They conjectured hardness
for the purely off-diagonal case, allowing a separate flip strength
at each vertex \cite[Sections~3.1--3.2]{prt}.
Theorem~\ref{thm:main} establishes this hardness even with all
flip strengths equal to one. The reduction must encode both the
original diagonal terms and the flip strengths in the constraint
graph.

A Hamiltonian is stoquastic in a given basis when its off-diagonal
entries are real and nonpositive in that basis. Bravyi, DiVincenzo,
Oliveira, and Terhal studied the complexity of the stoquastic
local Hamiltonian problem. Bravyi, Bessen, and Terhal introduced
\(\Stoq\) and proved completeness for Hamiltonians given as sums
of stoquastic terms acting on at most \(k\) qubits each, for any
fixed \(k\ge2\) \cite{bdot,bbt}. Bravyi and Hastings proved
\(\Stoq\)-completeness for the transverse-field Ising model on
graphs of maximum degree three, completing the classification of
ground-energy problems for fixed sets of two-qubit interactions
of Cubitt and Montanaro \cite{cm,bh}. Raza, Eisert, and Grilo
proved \(\Stoq\)-completeness for geometrically two-local
stoquastic Hamiltonians in one and two dimensions using sites
of dimension greater than two. Waite and Bremner established
\(\Stoq\)-completeness for two-local stoquastic Hamiltonians on
the square lattice of qubits \cite{reg,wb}. In the single-interaction
model, Hecker proved \(\Stoq\)-completeness for unweighted sums of
one fixed three-qubit stoquastic interaction that includes diagonal
terms \cite[Theorem~69]{hecker}. Here the constraint graph fixes a
purely off-diagonal flip term at each vertex, acting on the vertex
and its entire neighborhood. The reduction allows the maximum degree
of this graph to grow.

Grilo and Rozos proved \(\Stoq\)-completeness for sparse stoquastic
Hamiltonians with access to the locations and values of nonzero
entries \cite{grilo-rozos}. The edge list lets us enumerate the
at most \(n\) nonzero entries of each row of \(H_{\rm PXP}(G)\).
The matrix \((\Id+H_{\rm PXP}(G)/n)/2\) is therefore an instance
of their sparse model with spectrum in \([0,1]\).
Section~\ref{sec:membership} gives a direct verifier for this flip rule.

An \(\MA\) verifier is a randomized polynomial-time classical
algorithm that receives a polynomial-length classical witness. A
\(\Stoq\) verifier receives a quantum witness and uses reversible
Boolean gates and a single final measurement in the \(X\) basis.
The threshold problem of Theorem~\ref{thm:main} belongs to \(\MA\)
if and only if \(\Stoq=\MA\). Hardness and closure of \(\MA\)
under deterministic polynomial-time many-one reductions give
\(\Stoq\subseteq\MA\) from such a verifier, and \(\MA\subseteq\Stoq\)
is known \cite{bbt,agl}. The converse follows from membership of
the threshold problem in \(\Stoq\).

Aharonov, Grilo, and Liu show that \(\Stoq=\MA\) would follow
if general \(\Stoq\) verifiers could be amplified within the model
to completeness at least \(1-\operatorname{negl}(L)\) and
soundness at most \(1-1/\operatorname{poly}(L)\), where \(L\)
is the input length \cite[Corollary~1.4]{agl}.

Hamoudi, Le Borgne, and Teganahally Sridhara separate the classes
relative to a classical oracle by comparing the top adjacency
eigenvalue of a sparse graph given by an adjacency-list oracle
against two thresholds \cite{hls}. In Theorem~\ref{thm:main}, the
constraint graph is given explicitly and determines the implicit
configuration graph whose eigenvalue we compare.

The reduction replaces each source vertex by a complete bipartite
graph, which we call a module. Its configuration graph consists of
two weighted hypercubes joined at the empty configuration. The top
two eigenvectors are symmetric and antisymmetric under exchange of
the cubes. Their normalized sum and difference encode the source bit values zero
and one, with most of their squared norm on the left and right
cubes, respectively. Rescaling their eigenvalue separation gives
the desired flip strength on that bit. Each cube has one coordinate
with small initial flip weight, called its flag. Increasing the
right flag's weight supplies the source diagonal term up to a
controlled error. An edge between the right flags of two modules
forbids simultaneous occupation of those flags.

We bound the largest eigenvalue of the resulting weighted
configuration adjacency in both directions. For the lower bound,
we project an encoded source eigenvector onto the allowed physical
configurations. Each source edge has at least one endpoint in state
zero in every allowed source configuration. On the slice where the
right flag is occupied, paired Walsh characters have opposite signs,
so their contribution depends on the difference of their coefficients.
This cancellation bounds the right-flag amplitude of the encoded zero
and controls the energy loss from projection even
after rescaling the modules. For the upper bound, we assign an
auxiliary diagonal penalty to configurations violating the physical
flag constraints. The penalty vanishes on allowed configurations,
so the largest eigenvalue of the penalized operator is an upper bound.
Compressing this operator to the encoding approximates the source
operator with a diagonal penalty for each source edge whose two
endpoints are occupied. Two comparisons of diagonal
blocks bound the energy gain from states outside the encoding and
from configurations violating the source constraints.

Finally, we round the flip weights on a common rational grid and
rescale them to integers. Replacing a site of integer weight \(k\)
by a clique of \(k^2\) equivalent vertices gives a flip of strength
\(k\) on states invariant under permutations inside the clique.
The resulting adjacency has a maximizing vector invariant under
all these permutations, so its largest eigenvalue is exactly that
of the rounded, rescaled weighted instance.

Section~\ref{sec:membership} proves the full-space ground-energy
identity and membership in \(\Stoq\). Section~\ref{sec:hardness}
gives the construction and proves hardness. Section~\ref{sec:input}
prepares the source instance, Sections~\ref{sec:module}
and~\ref{sec:combine} prove the energy estimate, and
Section~\ref{sec:weights} obtains unit weights and rational
output thresholds.

\section{Ground energy and verification}\label{sec:membership}

Write \(\ket0,\ket1\) for the standard basis of \(\mathbb C^2\)
and \(\ket I\) for the tensor basis vector with a one at precisely the
vertices of \(I\). The notation \(\bra\psi\) denotes the adjoint of
\(\ket\psi\). The flip \(X\), sign operator \(Z\), and occupation
projector \(n_v\) are
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},
 \qquad Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},
 \qquad n_v=(\ket1\!\bra1)_v .
\]
A vertex subscript indicates the tensor factor on which an operator
acts, with the identity on all other factors. With \(u\sim v\)
denoting adjacency in \(G\), the flip rule of Section~\ref{sec:statement}
gives
\begin{equation}\label{eq:full}
 B_{G,w}=\sum_{v\in V} w_v X_v\prod_{u\sim v}(\Id-n_u),
 \qquad B_G=B_{G,\mathbf 1},
 \qquad H_{\rm PXP}(G)=-B_G.
\end{equation}
Here \(w=(w_v)_{v\in V}\) has nonnegative entries and \(\mathbf 1\)
denotes unit weights. The product projects onto configurations in
which all neighbors of \(v\) are empty. For an isolated vertex this
product is the identity. It commutes with \(X_v\), as it acts only
on other sites. The restriction of \(B_{G,w}\) to the blockade
subspace \(\Hil_G\) is the weighted configuration adjacency
\(A_{G,w}\), with entry \(w_v\) on an edge that flips \(v\).

We use \(\norm{\cdot}\) for the Euclidean norm on vectors and its
induced operator norm on matrices. In spectral formulas, \(E-B\)
denotes \(E\Id-B\). Conjugation by \(\prod_{v\in V} Z_v\) reverses
the sign of each \(X_v\) and fixes every occupation projector.
This conjugation also preserves \(\Hil_G\), so both overall sign
conventions give the same ground energy on either space. Park
and Yu use the same parity conjugation for the PXP chain
\cite{park-yu}.

\begin{proposition}[Full-space ground energy]\label{prop:full}
For arbitrary \(w_v\ge0\), one has
\(\topval(B_{G,w})=\topval(A_{G,w})\).
\end{proposition}

\begin{proof}
For a configuration \(S\subseteq V\), let \(U\) consist of the vertices
of \(S\) with a neighbor in \(S\). A flip occurs only at a site with
no occupied neighbor, so it preserves the set of edges with both
endpoints occupied and hence preserves \(U\). Grouping basis states
by \(U\) gives a block decomposition of \(B_{G,w}\).

Fix a set \(U\) that occurs in this decomposition. Write \(N[U]\)
for the union of \(U\) and all its neighbors, and let \(W=V\setminus N[U]\).
Every vertex of \(U\) has a neighbor in \(U\), and every vertex of
\(N[U]\setminus U\) must be empty, since otherwise it would belong to
\(U\). The configurations in the block are exactly the sets
\(U\cup I\) with \(I\) an independent set of the induced graph \(G[W]\).
Indeed, \(S\setminus U\) is independent and lies in \(W\). Conversely,
adding any independent set in \(W\) to \(U\) leaves \(U\) as the set of
occupied vertices with an occupied neighbor.

At vertices of \(W\), the flip rule depends only on the occupation
of neighbors in \(W\), since sites of \(N[U]\setminus U\) are empty
and no vertex of \(W\) is adjacent to \(U\). Thus the block is
\(A_{G[W],w|_W}\) under the identification \(\ket{U\cup I}\mapsto\ket I\).
When \(W=\varnothing\), this is the \(1\times1\) zero matrix indexed
by the empty set. The same matrix is a principal submatrix of \(A_{G,w}\),
on the independent sets contained in \(W\). By the Rayleigh principle
its largest eigenvalue is at most \(\topval(A_{G,w})\). The block
with \(U=\varnothing\) is \(A_{G,w}\) itself. Taking negatives at unit
weights gives the ground-energy identity in Theorem~\ref{thm:main}.
\end{proof}

A promise problem specifies disjoint sets of YES and NO inputs.
In \(\Stoq\), a uniform family of polynomial-size circuits acts on the
classical input, a quantum witness on polynomially many qubits, and
auxiliary qubits (ancillas) initialized in \(\ket0\) or
\(\ket+=(\ket0+\ket1)/\sqrt2\).
The allowed gates are NOT, CNOT, and Toffoli, which flip a target bit
with zero, one, or two controls, respectively. Each gate acts by
permuting computational basis states. The verifier measures one
qubit in the eigenbasis of \(X\) and accepts on eigenvalue \(+1\)
\cite{bbt,agl}.

For input length \(L\), the completeness and soundness thresholds
\(a(L)\) and \(b(L)\) must differ by at least an inverse polynomial
in \(L\). On a YES input some witness achieves acceptance probability
at least \(a(L)\). On a NO input every witness has acceptance
probability at most \(b(L)\). The verifier below encodes the quadratic
form of the full-space flip matrix \(B_G\) into this acceptance test.

\begin{proof}[Membership in Theorem~\ref{thm:main}]
Label the vertices \(1,\ldots,n\) and let
\(D=2^{\lceil\log_2 n\rceil}\). For each label \(1\le j\le D\),
we construct a permutation on the witness and a flag qubit
initialized to \(\ket0\). For \(j\le n\), let \(\ell_j(x)\)
be one if all neighbors of \(j\) are unoccupied in \(x\),
and zero otherwise. Here \(x\oplus e_j\) is \(x\) with bit \(j\)
toggled. For \(j>n\) set \(\ell_j(x)=0\). With \(f\) denoting
the flag bit, set
\[
 S_j(x,f)=
 \begin{cases}
 (x\oplus e_j,f), & \ell_j(x)=1,\\
 (x,f\oplus 1),   & \ell_j(x)=0 .
 \end{cases}
\]
This is an involution because neither flip changes any bit read by
\(\ell_j\). To implement \(S_j\), compute \(\ell_j(x)\) into a work bit
by checking the edge list, then use that bit to select which flip
to perform. The predicate has the same value on the output witness
string, so recomputing it into the work bit by XOR resets that bit
to zero. Each predicate evaluation can be implemented reversibly
by computing it into workspace, copying its value by CNOT, and
reversing the workspace computation. The verifier thereby implements
a permutation on the witness and flag with all work bits reset.

Prepare a register of \(\log_2 D\) ancillas in \(\ket+\) to select
the label, storing \(j-1\) in binary. For \(D=1\), the empty register
selects \(j=1\). Prepare a separate control qubit in \(\ket+\).
Apply \(S_j\) only in the control-one branch. For a fixed label \(j\)
and unit witness \(\ket\psi\), the state of the control, witness, and
flag is then
\[
 \frac{\ket0\ket{\psi,0}+\ket1 S_j\ket{\psi,0}}{\sqrt2}.
\]
The expectation of \(X\) on the control is
\(\operatorname{Re}(\bra{\psi,0}S_j\ket{\psi,0})\), since \(X\)
exchanges the two branches. Compress \(S_j\) to the subspace with
flag zero. For \(j\le n\), the compression is the \(j\)-th summand
of \(B_G\) in \eqref{eq:full}, since a blocked flip sends the flag
to one. For \(j>n\), the compression is zero.
The label is left unchanged, so distinct labels remain orthogonal
and the \(X\)-expectation is the average over \(j\). Thus the test
has \(X\)-expectation
\[
 \frac1D\,\bra\psi B_G\ket\psi .
\]
Its maximum over witnesses is \(\topval(B_G)/D=\topval(A_G)/D\),
by the Rayleigh principle and Proposition~\ref{prop:full}. The
acceptance probability is \((1+\langle X\rangle)/2\). The expectation
thresholds supplied by the graph promise are
\(\beta_1=nc/D\) on YES inputs and \(\beta_0=ns/D\) on NO inputs.
Their difference \(\Delta=\beta_1-\beta_0\) is at least
\((c-s)/2\), since \(n\le D<2n\).

To obtain acceptance thresholds that depend only on the input
length, use three choices for the operation in the control-one
branch. Use the label-controlled permutation above with weight
\(1/4\), the identity with weight \(q=1/2-(\beta_1+\beta_0)/8\),
and a flag flip with weight \(3/4-q\). With the identity, the
two branch states agree and the \(X\)-expectation is one. With a
flag flip, the flag states are orthogonal and the \(X\)-expectation
is zero. With these weights, the maximum \(X\)-expectation is
\[
 \frac12+\frac14\left(\frac{\topval(A_G)}D
                            -\frac{\beta_1+\beta_0}{2}\right).
\]
The maximum is at least \(1/2+\Delta/8\) on YES inputs and at
most \(1/2-\Delta/8\) on NO inputs.

Let \(\gamma(L)\in(0,1]\) be a fixed inverse-polynomial lower
bound on \(c-s\). For Theorem~\ref{thm:main}, take
\(\gamma(L)=1/L\), since the explicit vertex list gives \(n\le L\).
Choose \(r\ge2\) with \(2^{-r}\le\gamma(L)/32\) and
\(r=O(\log(L+1))\). Replace \(q\) by
\(\widehat q=2^{-r}\lfloor 2^r q\rfloor\). Since \(1/4\le q\le1/2\),
all three resulting weights are nonnegative multiples of \(2^{-r}\)
and sum to one. Prepare \(r\) ancillas in \(\ket+\) and partition
the selector strings into three intervals of the corresponding sizes
using reversible comparisons. The selector is left unchanged, so
measuring the control gives the weighted average of the three tests.
The rounding changes the \(X\)-expectation by at most
\(2^{-r}\le\Delta/16\) for every witness. The resulting maximum
acceptance probability is at least \(3/4+\Delta/32\) on YES inputs
and at most \(3/4-\Delta/32\) on NO inputs. In particular we may use
\(a(L)=3/4+\gamma(L)/64\) and \(b(L)=3/4-\gamma(L)/64\).

All arithmetic on the input thresholds and all edge-list checks
use polynomially many bit operations. A reversible parsing check
can route malformed encodings to a fixed operation. For a circuit indexed by
\(L\), allocate room for \(L\) witness qubits and
\(\lceil\log_2 L\rceil\) label qubits. The classical input determines
how many of these qubits to use. The test depends only on the
reduced state of the first \(n\) witness qubits. Acceptance is
linear in that state, so a mixture of witnesses cannot improve on
the maximum over pure states.

Compile the arithmetic and predicate computations into reversible
gates using the same compute, copy, and reverse procedure. Additional
controls can be implemented by computing their conjunction in clean
work bits with Toffoli gates, applying a controlled flip, and clearing
the work bits. Comparisons for the selector depend only on registers
left unchanged by the selected operation, so these comparisons can
also be uncomputed. This gives a uniformly constructible family with
polynomially many gates and ancillas and a single final \(X\)-basis
measurement.
\end{proof}

\section{Hardness reduction}\label{sec:hardness}

The reduction starts from Transverse Vertex Cover. In the
independent-set basis, the source operator \(T\) has both weighted
flips and diagonal terms. We simulate it first with weighted PXP,
using a pair of joined cubes to encode each source bit. We then
replace the weighted sites by cliques to obtain a unit-weight graph.

\begin{proposition}[Weighted PXP simulation]\label{prop:simulation}
For the operator \(T\) and tolerance \(\varepsilon\) from
Section~\ref{sec:input}, there is a simple graph \(G_{\rm w}\)
with positive site weights \(w\) and a scalar shift \(S_0\) such that
\[
 \abs{\topval(A_{G_{\rm w},w})-S_0-\topval(T)}\le\varepsilon .
\]
The graph can be constructed in deterministic polynomial time.
The weights and the magnitude of \(S_0\) are polynomially bounded
in the source input length.
Both the weights and \(S_0\) can be approximated to any prescribed
inverse-polynomial additive accuracy in deterministic polynomial time.
\end{proposition}

\subsection{Source problem and parameters}\label{sec:input}

We use the \(\Stoq\)-hardness of Transverse Vertex Cover from
Definition~3 and Theorem~4 of \cite{prt}. The source graph
\(G_0=(V_0,E_0)\) has \(m\ge1\) vertices. A vertex cover is a
set meeting every edge. The vertex-cover subspace is the span of
basis vectors indexed by such sets. In Definition~3 of \cite{prt},
each source edge \(ij\) imposes zero probability on the outcome \(00\)
at \(i,j\). Positivity of the density matrix forces its rows and
columns at all forbidden strings to vanish, since an entry has squared
magnitude at most the product of the corresponding diagonal entries.
The constraint therefore requires the state to be supported on
the vertex-cover subspace.

The source energy is the least eigenvalue of \(\sum_i c_i\phi_i\)
compressed to this subspace. Here \(c_i\ge0\) and each \(\phi_i\) is
a one-qubit projector with nonpositive real off-diagonal entries and
\(\operatorname{tr}(Z\phi_i)\le0\). The YES and NO cases have energy
at most \(a_{\mathrm{src}}\) and at least \(b_{\mathrm{src}}\),
respectively, with a rational threshold pair separated by an
inverse-polynomial gap. We use the hard family from Theorem~4 of
\cite{prt}. Its polynomial penalty scale and fixed powers and roots
give a polynomial bound on the sum of the local coefficient magnitudes
and allow the local matrix entries to be evaluated to polynomial bit
precision in polynomial time.

Complementing each bit sends a vertex cover to the independent
set of uncovered vertices. In this new basis the local matrix
\(\phi_i\) is \(X\phi_iX\), which exchanges its two diagonal entries.
Subtracting \(c_i X\phi_iX\) from
\(c_i(\phi_i)_{11}\Id\) gives a zero diagonal entry at occupation
zero and the coefficient \(a_i^{\rm in}\) below at occupation one.
The off-diagonal entry of the resulting matrix is \(t_i^{\rm in}\).
With \(P\) the orthogonal projector onto \(\Hil_{G_0}\), the
operator to maximize is
\begin{equation}\label{eq:target}
 \begin{gathered}
 T_{\rm in}=
 P\left(\sum_i t_i^{\rm in}X_i+\sum_i a_i^{\rm in} n_i\right)
 P\big|_{\Hil_{G_0}},\\
 t_i^{\rm in}=-c_i(\phi_i)_{01}\ge0,\qquad
 a_i^{\rm in}=c_i\bigl((\phi_i)_{11}-(\phi_i)_{00}\bigr)\ge0 .
 \end{gathered}
\end{equation}
Indeed, the trace condition on \(Z\phi_i\) gives
\((\phi_i)_{11}\ge(\phi_i)_{00}\), and the off-diagonal sign
condition gives \(t_i^{\rm in}\ge0\). The original minimum is
\(C-\topval(T_{\rm in})\), where \(C=\sum_i c_i(\phi_i)_{11}\).
To obtain rational thresholds, take
\(\rho=(b_{\mathrm{src}}-a_{\mathrm{src}})/4\) and compute a
rational \(\widehat C\) within \(\rho\) of \(C\).
Using \(\widehat C-\rho\le C\le\widehat C+\rho\), on YES inputs
\(\topval(T_{\rm in})\) is at least
\(u=\widehat C-a_{\mathrm{src}}-\rho\), and on NO inputs it is
at most \(\ell=\widehat C-b_{\mathrm{src}}+\rho\).
The new gap is half the original gap. Set
\(\delta=\min\{1,u-\ell\}\) and \(\varepsilon=\delta/100\);
\(\varepsilon\) will be the error budget for each approximation.

Approximate each of the \(2m\) coefficients of \eqref{eq:target}
to within \(\varepsilon/(4m)\) by a rational, replacing any negative
approximation by zero. The total absolute error is at most
\(\varepsilon/2\). Raise every rounded flip coefficient below
\(\varepsilon/(2m)\) to that value. This increases the total
absolute error by at most \(\varepsilon/2\), and it ensures
a positive module scale even when an input flip coefficient vanishes.
Denote the new coefficients by \(t_i>0\) and \(a_i\ge0\), and
write \(T\) for the operator \eqref{eq:target} with the new
coefficients. Put \(t_{\min}=\min_i t_i\). Since \(X_i\) and
\(n_i\) have norm one and compression cannot increase the norm,
we have \(\norm{T-T_{\rm in}}\le\varepsilon\).
The variational principle gives
\begin{equation}\label{eq:preprocess}
  \abs{\topval(T)-\topval(T_{\rm in})}\le\varepsilon .
\end{equation}
Choose \(p\) to be the smallest power of two at least
\[
 2^{20}+m+\abs{E_0}+\sum_i(t_i+a_i)+t_{\min}^{-1}+\varepsilon^{-1}.
\]
The coefficient bounds, \(t_{\min}^{-1}\le 2m/\varepsilon\),
and the promise gap make \(p\) polynomially bounded in the source
input length.
Define
\begin{equation}\label{eq:scales}
  d=200\log_2 p,\qquad N=2^{d+1}=2p^{200},\qquad
  \mu=p^{-20},\qquad h=d+\mu,\qquad U=p^5 .
\end{equation}
For these parameters \(4000\le d\le p\), since
\(200k\le 2^k\) for integers \(k\ge20\). Here \(d\) counts the
ordinary coordinates of a cube, \(N\) counts all its configurations,
and \(\mu\) is the weight of its remaining coordinate. The scale \(U\)
is used in the upper bound of Section~\ref{sec:combine}.

\subsection{The two-cube encoding}\label{sec:module}

For each source vertex, take a copy of \(K_{d+1,d+1}\) with sides
called left and right. Each side has \(d\) sites with flip weight
one and one distinguished site, its flag, with flip weight
\(\mu\). An independent set lies on one side, and the empty set
belongs to both. Thus the configuration graph is two weighted
\((d+1)\)-dimensional hypercubes, each with \(N\) configurations,
identified at their common empty configuration \(c_0\).
Write \(A\) for the adjacency matrix on this joined graph, and
\(\Hil_{\rm module}\) for its coordinate space. Figure~\ref{fig:cubes}
shows the physical input and the resulting configuration graph
in the case of two sites per side.

\begin{figure}[tbp]
\centering
\setlength{\unitlength}{1.55pt}
\begin{picture}(248,66)(0,0)
  \put(47,60){\makebox(0,0){\small (a) Physical constraint graph}}
  \put(21,15){\line(1,0){30}}
  \put(21,45){\line(1,0){30}}
  \put(21,15){\line(1,1){30}}
  \put(21,45){\line(1,-1){30}}
  \put(21,15){\circle{3}}
  \put(21,45){\circle{3}}
  \put(51,15){\circle{3}}
  \put(51,45){\circle*{3}}
  \put(17,45){\makebox(0,0)[r]{\(\scriptstyle l\)}}
  \put(58,46){\makebox(0,0)[l]{\(\scriptstyle r\)}}
  \put(21,7){\makebox(0,0){\small left}}
  \put(51,7){\makebox(0,0){\small right}}

  \put(170,60){\makebox(0,0){\small (b) Independent-set configuration graph}}
  \put(122,28){\line(1,1){22}}
  \put(166,28){\line(-1,-1){22}}
  \put(166,28){\line(1,-1){22}}
  \put(188,50){\line(1,-1){22}}
  {\thicklines
  \put(122,28){\line(1,-1){22}}
  \put(144,50){\line(1,-1){22}}
  \put(166,28){\line(1,1){22}}
  \put(188,6){\line(1,1){22}}
  }
  \put(122,28){\circle{3}}
  \put(144,50){\circle{3}}
  \put(144,6){\circle{3}}
  \put(166,28){\circle{3}}
  \put(188,6){\circle{3}}
  \put(188,50){\circle*{3}}
  \put(210,28){\circle*{3}}
  \put(138,6){\makebox(0,0)[r]{\(\scriptstyle \{l\}\)}}
  \put(166,17){\makebox(0,0){\(\scriptstyle c_0\)}}
  \put(192,51){\makebox(0,0)[l]{\(\scriptstyle \{r\}\)}}
  \put(214,28){\makebox(0,0)[l]{\(\scriptstyle \{r,s\}\)}}
\end{picture}
\caption{The two graphs of a module with \(d=1\). In (a), the flags
are \(l\) on the left and \(r\) on the right. The other right-hand
vertex is \(s\). In (b), the
two squares meet at the empty configuration \(c_0\). The filled
configurations contain \(r\). Thick edges flip a flag and have
weight \(\mu\). Thin edges have weight one. The crossing in (a)
does not denote a vertex.}
\label{fig:cubes}
\end{figure}

Let \(R\) project onto configurations with the right flag occupied.
Let \(F\) be the right-flag flip with coefficient one, so the actual
right-flag term in \(A\) is \(\mu F\). An isometry \(W\) encodes
one source qubit in the span of the two leading eigenvectors of \(A\).
We write \(W^\dagger QW\) for the compression of a physical operator
\(Q\) to this space in the encoded basis. The compression of \(F\)
will approximate \(z=\ket1\!\bra1\), so changing the weight of the
right-flag flip produces a diagonal term on the source qubit.

For each source edge, every feasible source configuration has
at least one endpoint in state zero. The small right-flag amplitude
\(\norm{RW\ket0}\) lets us project the encoded source state onto
the allowed physical configurations. After rescaling the modules
and subtracting a scalar shift, the physical operator has norm at
most \(20pN\) by \eqref{eq:physical-norm}. The bound
\(b\le p^{-36}/N\) in \eqref{eq:loss} on the discarded squared
norm keeps the term quadratic in the discarded vector small.

\begin{lemma}[Doublet and flag estimates]\label{lem:doublet}
The two largest eigenvalues of \(A\) are simple. Write them as
\(E_+>E_-\), with eigenvectors symmetric and antisymmetric,
respectively, under exchange of the cubes. Then
\begin{equation}\label{eq:brackets}
 \frac{d}{4N}< E_+-h < \frac{4d}{N},\qquad
 \frac{d}{4N}< h-E_- < \frac{4d}{N},\qquad \lambda_3(A)\le h-\mu .
\end{equation}
Here \(\lambda_3(A)\) is the third largest eigenvalue, counted
with multiplicity. Put \(\bar E=(E_++E_-)/2\) and
\(\tau=(E_+-E_-)/2\). There is an isometry
\(W:\mathbb C^2\to\Hil_{\rm module}\) with real matrix entries
and range spanned by the two leading eigenvectors such that
\begin{align}
 W^\dagger A W &= \bar E\Id+\tau X,\label{eq:code}\\
 \norm{W^\dagger F W-z}&\le 201p^{-99},&
 \norm{W^\dagger R W-z/2}&\le 200p^{-99},\label{eq:compress}\\
 \norm{RW\ket0}&\le \frac{512p^{-19}}{\sqrt N}.\label{eq:leak}
\end{align}
\end{lemma}

\begin{proof}
\emph{Locations of the eigenvalues.}
Let \(B\) be the adjacency matrix of a single weighted cube.
Its orthonormal Walsh basis is indexed by
\(S\subseteq\{1,\ldots,d\}\) and \(b\in\{0,1\}\), with vector
\[
 \chi_{S,b}(x,y)=N^{-1/2}(-1)^{\sum_{j\in S}x_j+by},
 \qquad (x,y)\in\{0,1\}^d\times\{0,1\}.
\]
A flip in coordinate \(j\) multiplies this character by \(-1\)
when \(j\in S\), and by \(+1\) otherwise. The flag flip has sign
\((-1)^b\). Adding these contributions gives eigenvalue
\(h-2\abs S-2b\mu\). In particular the uniform character has
eigenvalue \(h\), and every character takes the value \(N^{-1/2}\)
at \(c_0\).

Exchange of the cubes commutes with \(A\), so the eigenspaces
can be studied in its even and odd sectors. In both sectors the
equation away from \(c_0\) is the cube eigenvalue equation. To
impose the equation at \(c_0\), use the diagonal entry of the
resolvent at that vertex. For \(E=h+e\) outside the spectrum of
\(B\), expansion in the Walsh basis gives
\begin{equation}\label{eq:green}
 \mathcal G(h+e)
  =\bra{c_0}(h+e-B)^{-1}\ket{c_0}
  =\frac{1}{Ne}+g(e),\qquad
 g(e)=\frac1N\sum_{k=0}^d\sum_{b=0}^1{}'
             \frac{\binom dk}{e+2k+2b\mu}.
\end{equation}
The prime omits \((k,b)=(0,0)\), whose contribution is the pole
\(1/(Ne)\).

Write \(f\) for the restriction of a joined eigenvector to the
left cube, including \(c_0\). Away from \(c_0\) the eigenvalue
equation is the ordinary cube equation, so \((E\Id-B)f\) is
supported at \(c_0\). If \(E\) lies outside the cube spectrum,
any such \(f\) is a scalar multiple of
\((E\Id-B)^{-1}\ket{c_0}\). What remains is the equation at
the common vertex.

\emph{Odd sector.} Antisymmetry forces \(f(c_0)=0\). When this
holds, the neighbor contributions from the two cubes at \(c_0\)
cancel. Thus the scalar equation for a nonzero \(f\) is
\(\mathcal G(E)=0\).

\emph{Even sector.} The two profiles agree. The joined equation
at \(c_0\) is \(Ef(c_0)=2(Bf)(c_0)\), so
\((E\Id-B)f=(E/2)f(c_0)\ket{c_0}\). Applying the inverse and
evaluating at \(c_0\) gives \(\mathcal G(E)=2/E\) for \(E\)
near \(h\). Here \(f(c_0)\ne0\), since otherwise invertibility
gives \(f=0\).

Conversely, each scalar equation gives a joined eigenvector by
taking \(f=(E\Id-B)^{-1}\ket{c_0}\) and extending it to the
right cube with the stated sign.

In either scalar equation the pole \(1/(Ne)\) is balanced by
terms of order \(1/d\). This explains why the roots lie at distance
of order \(d/N\) from \(h\). To make this precise, we bound
the remainder \(g(e)\), whose summands concentrate around \(k=d/2\).
\begin{equation}\label{eq:g-bounds}
 \frac{3}{4d}<g(e)<\frac{5}{4d}\qquad(\abs e\le\mu).
\end{equation}
Indeed, let \(Y\) have the binomial distribution with parameters
\(d\) and \(1/2\), and put
\(q_{\mathrm{tail}}=\Pr(\abs{Y-d/2}>d/20)\).
The exponential moment of \(Y-d/2\) is
\(\cosh(t/2)^d\le\exp(dt^2/8)\), using
\(\cosh x\le\exp(x^2/2)\), which follows termwise from the power
series. Applying Markov's inequality with \(t=1/5\) to either
tail gives \(q_{\mathrm{tail}}\le2\exp(-d/200)\).
In \(g(e)\), the weight \(\binom dk/N\) at a given \(k,b\)
is one half of \(\Pr(Y=k)\).
In the central window the denominators belong to
\([0.9d-1,1.1d+3]\). Outside the window the denominators with
\(k\ge1\) are at least one, and the term with \(k=0,b=1\) is
at most \(1/(N\mu)\). Consequently
\[
 \frac{1-q_{\mathrm{tail}}}{1.1d+3}
  \le g(e)\le \frac1{0.9d-1}+q_{\mathrm{tail}}+\frac1{N\mu}.
\]
For \(d\ge4000\) the tail is at most \(1/(100d)\), since
\(2d\exp(-d/200)\) is decreasing there and is below \(1/100\)
at \(d=4000\). Also \(d/(N\mu)\le1/(2p^{179})<1/100\).
These bounds give \eqref{eq:g-bounds}.

Since \(d\le p\) and \(N\mu=2p^{180}\), we have \(4d/N<\mu\).
For \(h-\mu\le E\le h+\mu\), the interval \(d\le E\le d+2\mu\)
gives \(3/(2d)<2/E<5/(2d)\). In the odd equation
the values of \(\mathcal G\) at \(e=-4d/N\) and \(e=-d/(4N)\)
have signs \(+\) and \(-\), by \eqref{eq:g-bounds}. In the
even equation the values of \(\mathcal G(E)-2/E\) at
\(e=d/(4N)\) and \(e=4d/N\) also have signs \(+\) and \(-\).
Both intervals avoid the cube spectrum, so continuity and the
sign changes give a root in each interval. Write \(A_{\rm even}\)
and \(A_{\rm odd}\) for the matrices in the orthonormal bases of
symmetric and antisymmetric pairs of cube vertices. The even basis
also includes the shared vertex \(c_0\). The couplings to that vertex
in \(A_{\rm even}\) are those of \(B\) multiplied by \(\sqrt2\).
Every other entry in either block is the corresponding one-cube entry.
Thus
\[
 A_{\rm even}\setminus c_0=A_{\rm odd}=B\setminus c_0 ,
\]
where \(\setminus c_0\) deletes the row and column of \(c_0\).
Interlacing with \(B\) gives
\[
 \lambda_2(A_{\rm odd})\le\lambda_2(B)=h-2\mu.
\]
Since the odd root lies above \(h-\mu\), it is the simple
largest eigenvalue \(E_-\) of \(A_{\rm odd}\). Interlacing
with \(A_{\rm even}\) gives \(\lambda_2(A_{\rm even})\le E_-<h\),
so the even root above \(h\) is the simple largest eigenvalue
\(E_+\) of \(A_{\rm even}\).
For \(h-\mu<E<h\) we have
\(\mathcal G(E)\le g(E-h)<2/E\), so there is no even eigenvalue
in that interval. All remaining eigenvalues of both blocks are
therefore at most \(h-\mu\), and \(E_+\) and \(E_-\) are the
unique roots in their respective intervals. This proves
\eqref{eq:brackets}.

\emph{Normalized eigenvectors.}
Let \(\mathbf u=\chi_{\varnothing,0}\) be the uniform unit vector
on one cube. Normalize the coefficient of \(\mathbf u\) to one.
The character expansion of the resulting eigenvector profile is
\begin{equation}\label{eq:profile}
 f_e=e\sqrt N\,(E\Id-B)^{-1}\ket{c_0}=\mathbf u+v_e,\qquad
 v_e=\sum_{(S,b)\ne(\varnothing,0)}
       \frac{e}{e+2\abs S+2b\mu}\,\chi_{S,b}.
\end{equation}
Write \(\zeta=d/\sqrt N+d/(N\mu)\). The coefficients with
\(\abs S\ge1\) have absolute value
at most \(4d/N\), since their denominators are at least one.
There are fewer than \(N\) such terms. The remaining coefficient,
at \(S=\varnothing,b=1\), is at most \(4d/(N\mu)\) in
absolute value. Hence \(\norm{v_e}\le4\zeta\).
At the odd root \(f_e(c_0)=0\). At the even root
\(f_e(c_0)=2e\sqrt N/E\) and \(\abs{f_e(c_0)}\le8/\sqrt N\).
Join identical profiles for the even vector. For the odd vector
use \(f_e\) on the left and \(-f_e\) on the right. If \(q_\pm\)
are the norms of the joined vectors, counting the shared vertex
once gives
\[
 q_\pm^2=2\bigl(1+\norm{v_{E_\pm-h}}^2\bigr)
                -\abs{f_{E_\pm-h}(c_0)}^2,\qquad
 \abs{q_\pm^2-2}\le D_q:=32\zeta^2+64/N.
\]
Since \(d\le p\), we have
\(\zeta\le p^{-99}/\sqrt2+p^{-179}/2\le p^{-99}\).
Also \(N^{-1}\le\zeta^2\), so \(D_q\le96\zeta^2\le\zeta\).
In particular \(q_\pm\ge1\)
and \(\abs{q_\pm^{-1}-2^{-1/2}}\le D_q\), by the mean-value
theorem for \(x^{-1/2}\) on \(x\ge1\).
Denote the normalized joined vectors by \(\psi_+,\psi_-\).
Their sum adds the left-cube amplitudes, and their difference
adds the right-cube amplitudes. Hence use
\[
 W\ket0=\frac{\psi_++\psi_-}{\sqrt2},\qquad
 W\ket1=\frac{\psi_+-\psi_-}{\sqrt2}.
\]
These two vectors are orthonormal. Acting with \(A\) on \(W\ket0\)
gives \(\bar E W\ket0+\tau W\ket1\), and acting on \(W\ket1\)
exchanges the roles of the two columns. This is \eqref{eq:code}.

\emph{Flag occupation of the encoded zero state.}
Restrict \(v_e\) to \(y=1\), where the right flag is occupied.
On this set, \(\chi_{S,0}\) and \(\chi_{S,1}\) are opposite
multiples of the same unit Walsh character on the other \(d\)
coordinates. The two multipliers are \(1/\sqrt2\) and
\(-1/\sqrt2\). For \(S\ne\varnothing\), the coefficient of
that unit character in the restriction is therefore \(1/\sqrt2\)
times the difference bounded by
\[
 \abs{\frac{e}{e+2\abs S}-\frac{e}{e+2\abs S+2\mu}}
           \le \frac{2\abs e\mu}{\abs S^2}.
\]
Both denominator factors are at least \(\abs S\), since
\(\abs e\le\mu\le1\). Characters for distinct sets \(S\) remain
orthogonal after restriction, and the unpaired \(S=\varnothing,b=1\)
coefficient is at most \(4d/(N\mu)\) in absolute value.
Using \(\abs e\le4d/N\) and fewer than \(N\) coefficients
gives a norm bound of \(8d\mu/\sqrt N+4d/(N\mu)\) on the
slice. On the right cube, \(W\ket0\) is the difference between the
normalized profiles \(f_{E_+-h}/q_+\) and \(f_{E_--h}/q_-\),
divided by \(\sqrt2\). The uniform terms cancel up to their
normalizations, leaving coefficient of magnitude
\(\abs{q_+^{-1}-q_-^{-1}}/\sqrt2\le2D_q\).
The two restricted remainders each enter with a prefactor
of absolute value at most one, since \(q_\pm\ge1\). Put
\[
 \eta=\frac{d\mu}{\sqrt N}+\frac d{N\mu}
                +\frac{d^2}N+\frac{d^2}{N^2\mu^2}.
\]
Then
\[
 \norm{RW\ket0}\le
 16d\mu/\sqrt N+8d/(N\mu)+2D_q
 \le 256\eta .
\]
The last inequality follows by substituting
\(D_q=32\zeta^2+64/N\) and
\(\zeta^2\le 2d^2/N+2d^2/(N^2\mu^2)\).
The paired coefficient estimate supplies the extra factor of
\(\mu\) in \(d\mu/\sqrt N\). Substituting \(N=2p^{200}\),
\(\mu=p^{-20}\), and \(d\le p\) gives
\[
 \sqrt N\eta
   =d\mu+\frac d{\sqrt N\mu}+\frac{d^2}{\sqrt N}
              +\frac{d^2}{N^{3/2}\mu^2}
   \le p^{-19}+p^{-79}+p^{-98}+p^{-258}\le 2p^{-19}.
\]
Thus \(256\eta\le512p^{-19}/\sqrt N\), as required in \eqref{eq:leak}.

\emph{Compression of the flag operators.}
Let \(V_{\mathrm{unif}}\) have columns \(u_L,u_R\), the unit
uniform vectors on the two cubes including the shared vertex.
For either unnormalized joined profile, the two embedded copies
of \(v_e\) contribute an error of norm at most \(2\norm{v_e}\)
relative to \(u_L\pm u_R\). In the even case we must also
subtract a copy of the amplitude \(f_e(c_0)\), which the sum
of the profiles counts twice. In the odd case the shared amplitude
is zero. The total error is at most
\(2\norm{v_e}+\abs{f_e(c_0)}\le16\zeta\).
Normalizing gives
\(\norm{\psi_\pm-(u_L\pm u_R)/\sqrt2}\le16\zeta+2D_q\).
The definition of \(W\) now bounds each column difference
by \(40\zeta\), hence \(\norm{W-V_{\mathrm{unif}}}\le60\zeta\).
The Gram matrix of \(u_L,u_R\) has off-diagonals \(1/N\),
so \(\norm{V_{\mathrm{unif}}}\le2\).

Directly, \(V_{\mathrm{unif}}^\dagger R V_{\mathrm{unif}}=z/2\),
since half the configurations on the right have the flag occupied.
Also \(V_{\mathrm{unif}}^\dagger F V_{\mathrm{unif}}=z+X/N\).
The flip operator \(F\) fixes \(u_R\) and takes the shared-vertex
amplitude of \(u_L\) to the right-flag singleton. Both \(R\)
and \(F\) have norm at most one. For either operator the norm
error from replacing \(V_{\mathrm{unif}}\) by \(W\) is at most
\((1+2)60\zeta\), by expanding the difference of the two
compressions. Thus the errors are bounded by \(200\zeta+N^{-1}\)
for \(F\) and \(200\zeta\) for \(R\). Using
\(\zeta\le p^{-99}\) and \(N^{-1}\le p^{-99}\) gives \eqref{eq:compress}.
\end{proof}

\subsection{Enforcing the source constraints}\label{sec:combine}

The operators below have a subspace containing the states of
interest and a complementary subspace whose energies lie lower.
The following estimate bounds the energy gain from mixing the two
subspaces.

\begin{lemma}[Two-block estimate]\label{lem:block}
Let a self-adjoint matrix act on an orthogonal sum of two subspaces.
Suppose the largest eigenvalue of its first diagonal block is
\(\alpha\), the largest eigenvalue of its second is at most
\(\alpha-g\) for \(g>0\), and the off-diagonal block has norm
at most \(v\). The largest eigenvalue of the full matrix lies
in \([\alpha,\alpha+v^2/g]\).
\end{lemma}

\begin{proof}
A unit eigenvector of the first block at \(\alpha\) gives the
lower bound by the Rayleigh principle. On any unit vector whose
two components have norms \(a,b\), the Rayleigh quotient is at most
\[
 \alpha(a^2+b^2)-g b^2+2vab
       \le \alpha+\frac{v^2a^2}{g}\le\alpha+\frac{v^2}{g}.
\]
The bound uses \(-gb^2+2vab\le v^2a^2/g\), obtained by
completing the square. If the second block is absent the same conclusion
holds with zero error.
\end{proof}

Take one module for each vertex \(i\in V_0\). Initially the
modules are disjoint. By \eqref{eq:code}, scaling module \(i\) by
\(L_i=t_i/\tau\) gives the desired \(t_iX_i\) on its encoded qubit,
plus a scalar. By \eqref{eq:compress}, adding \(a_i\) to the
right-flag flip weight approximates \(a_i n_i\) on that qubit.
Thus the site weights are \(L_i\) at the ordinary coordinates,
\(\mu L_i\) at the left flag, and \(\mu L_i+a_i\) at the right
flag.

Work in the tensor product of the module spaces. A subscript \(i\)
extends an operator on one module by identities on the others.
Let \(H_0\) be the sum of scaled modules and \(H\) the operator
after adding the flag terms. The tensor product isometry
\(W_{\rm all}\) embeds the logical space into this product space.
We call its image the code. The sum of the local scalar shifts
is \(S_0\). In formulas,
\[
 H_0=\sum_i L_i A_i,\qquad H=H_0+\sum_i a_i F_i,\qquad
 S_0=\sum_i L_i\bar E,\qquad W_{\rm all}=W^{\otimes m}.
\]
For every source edge \(ij\in E_0\), add an edge between the
right flags of modules \(i\) and \(j\). The new edge forbids the
simultaneous occupation of these two flags. Since all these
occupation tests are diagonal, the product of their complementary
projections is the projector onto the independent-set space of
the resulting graph \(G_{\rm w}\). In the product space it is
\[
 J=\prod_{ij\in E_0}(\Id-R_iR_j).
\]
Adding the new edges leaves all flip weights fixed and deletes
exactly the transitions with an endpoint outside \(\ran J\).
Thus the weighted adjacency of \(G_{\rm w}\) is the compression
\(H_{\rm hard}=JHJ|_{\ran J}\).

\begin{proof}[Proof of the energy bound in Proposition~\ref{prop:simulation}]
\emph{Upper bound.}
Penalize simultaneous right-flag occupation on the whole
product space by using
\[
 H_{\rm soft}=H-U\sum_{ij\in E_0}R_iR_j.
\]
The penalty vanishes on \(\ran J\), so \(\topval(H_{\rm hard})\le
\topval(H_{\rm soft})\).
The first application of Lemma~\ref{lem:block} compares the code
with its orthogonal complement. The operator \(H_0\) preserves both.
Its largest eigenvalue on the code is \(S_0+\sum_i t_i\), by
\eqref{eq:code}. To form an eigenbasis of \(H_0\), take tensor
products of module eigenvectors. Outside the code, at least one
factor has eigenvalue at most \(h-\mu\), in place of the largest
module eigenvalue \(E_+>h\). Thus that block has top eigenvalue
at most \(S_0+\sum_i t_i-g_0\), where \(g_0=\mu\min_i L_i\).
The added flag terms and penalties together have norm at most
\(v_0=p+Up\), since each term has norm at most one before its
coefficient, \(\sum_i a_i\le p\), and \(\abs{E_0}\le p\).
The top of the perturbed code block is at least
\(S_0+\sum_i t_i-v_0\). Its separation from the top of the
complementary diagonal block is at least \(g_0-2v_0\), and
the off-diagonal norm is at most \(v_0\). When \(g_0>2v_0\),
Lemma~\ref{lem:block} bounds the error from compression to the
code by \(v_0^2/(g_0-2v_0)\).

To estimate this error, use \(\tau\le4d/N\) and \(t_{\min}\ge1/p\),
then substitute \(N=2p^{200}\), \(\mu=p^{-20}\), \(d\le p\),
and \(U=p^5\). This gives
\[
 g_0\ge\frac{\mu N}{4dp}=\frac{p^{179}}{2d}\ge\frac{p^{178}}2,
 \qquad v_0=p+p^6\le2p^6.
\]
In particular \(g_0-2v_0\ge p^{178}/4\), so the error is at most
\[
 \frac{v_0^2}{g_0-2v_0}\le
 \frac{4p^{12}}{p^{178}/4}=16p^{-166}<p^{-2}.
\]

On the code, \(W_{\rm all}^\dagger H_0 W_{\rm all}-S_0\Id
=\sum_i t_iX_i\). The compressed right-flag flips approximate
the logical projectors \(n_i\), and the compressed products
of two right-flag occupation projectors approximate \(n_i n_j/4\).
The resulting logical operator is
\[
 T_{\rm soft}=\sum_i t_i X_i+\sum_i a_i n_i
                 -\frac{U}{4}\sum_{ij\in E_0} n_i n_j
\]
on the logical qubits. The compression of \(R_iR_j\) is the
tensor product of the individual compressions. Replacing the
two factors by \(n_i/2\) and \(n_j/2\) changes their product
by at most \(400p^{-99}\), by \eqref{eq:compress} and the norm
bound of one on every factor. The one-site errors for \(F_i\)
are at most \(201p^{-99}\). Summing with their respective weights
bounds the compression error by
\begin{align*}
 \norm{W_{\rm all}^\dagger H_{\rm soft}W_{\rm all}
        -S_0\Id-T_{\rm soft}}
 &\le (201p+400Up)p^{-99}\\
 &\le1600p^{-93}<p^{-2}.
\end{align*}

The second application of Lemma~\ref{lem:block} separates
the independent-set configurations of \(G_0\) from the infeasible
ones. On the independent-set block, the penalty vanishes and
the compression is \(T\). The Rayleigh quotient of the empty
configuration is zero, so \(\topval(T)\ge0\). Every infeasible
configuration has an occupied source edge and hence a penalty at
most \(-U/4\). The unpenalized operator has norm at most \(p\),
which bounds both its contribution to the infeasible block and the
off-diagonal coupling. The penalty contributes no coupling because
it is diagonal in the configuration basis.
If the infeasible block is present, another application of
Lemma~\ref{lem:block} gives
\[
   \topval(T_{\rm soft})\le \topval(T)+\frac{p^2}{U/4-p}.
\]
When the infeasible block is absent there is no error at this
step. Substituting \(U=p^5\) gives \(U/4-p\ge U/8\) and hence
\[
 \frac{p^2}{U/4-p}\le \frac{8p^2}{p^5}=8p^{-3}<p^{-2}.
\]
The comparisons give the chain
\[
 \topval(H_{\rm hard})
 \le \topval(H_{\rm soft})
 \le S_0+\topval(T_{\rm soft})+2p^{-2}
 \le S_0+\topval(T)+3p^{-2}.
\]

\emph{Lower bound.}
Let \(\psi\) be a unit eigenvector of \(T\) at its largest
eigenvalue, extended by zero to the infeasible configurations.
We will bound the squared norm lost when projecting
\(\Phi=W_{\rm all}\psi\) by \(J\). For a source edge
\(ij\), write
\[
 \psi=\ket{00}\otimes\psi_{00}
      +\ket{01}\otimes\psi_{01}
      +\ket{10}\otimes\psi_{10},
\]
where each \(\psi_{xy}\) lives on the remaining \(m-2\) sites.
Since \(\psi\) is a unit vector, the three squared norms sum to one.
There is no \(\ket{11}\) term because \(ij\) is an edge. Write
\(r\le1\) for the right-hand side of \eqref{eq:leak}, so
\(\norm{RW\ket0}\le r\) and \(\norm{RW\ket1}\le1\). The pair
expansion gives a factor of \(r\) for each zero on the edge.
The isometry on the remaining sites preserves norms, so the
triangle inequality and Cauchy--Schwarz give
\[
 \norm{R_iR_j\Phi}
 \le r^2\norm{\psi_{00}}+r\norm{\psi_{01}}+r\norm{\psi_{10}}
 \le\sqrt{r^4+2r^2}\le2r .
\]
The squared norm discarded by \(J\) is
\(b=\norm{(\Id-J)\Phi}^2\). The projections \(R_iR_j\) commute,
so the union bound in their joint diagonal basis gives
\(\Id-J\le\sum_{ij\in E_0}R_iR_j\). Taking expectations in
\(\Phi\) yields \(b\le4\abs{E_0}r^2\). Substitute the module
bound and use \(\abs{E_0}\le p\) and \(p\ge2^{20}\) to obtain
\begin{equation}\label{eq:loss}
 r=\frac{512p^{-19}}{\sqrt N},
 \qquad
 b\le4p\left(\frac{512p^{-19}}{\sqrt N}\right)^2
   =\frac{2^{20}p^{-37}}{N}\le\frac{p^{-36}}{N}.
\end{equation}

Write \(H'=H-S_0\Id\). Because the code is invariant under
\(H_0\), we have
\((H_0-S_0\Id)\Phi=W_{\rm all}\sum_i t_iX_i\psi\).
Together with \(\norm{F_i}\le1\), this gives
\(\norm{H'\Phi}\le\sum_i(t_i+a_i)\le p\).
By \eqref{eq:compress} and feasibility of \(\psi\),
\[
  \abs{\ip{\Phi}{H'\Phi}-\topval(T)}
        \le 201p^{-98}<p^{-2}.
\]
On the full product space,
\begin{equation}\label{eq:physical-norm}
 \norm{H'}\le (2h+\abs{\bar E})\sum_i L_i+\sum_i a_i
             \le20pN .
\end{equation}
The last inequality uses \(\norm{A_i}\le2h\) by the maximum row
sum, \(\abs{\bar E}\le h+1\), and \(\sum_i L_i\le4pN/d\).

Let \(\chi=(\Id-J)\Phi\). By \eqref{eq:loss},
\(\norm{J\Phi}^2=1-b>0\). The normalized trial vector for
\(H_{\rm hard}\) is therefore \((\Phi-\chi)/\sqrt{1-b}\).
Expanding its \(H'\) expectation and subtracting
\(\ip{\Phi}{H'\Phi}\) gives
\[
 \frac{-2\operatorname{Re}\ip{\chi}{H'\Phi}
              +\ip{\chi}{H'\chi}+b\,\ip{\Phi}{H'\Phi}}{1-b}.
\]
The mixed term uses the bound \(\norm{H'\Phi}\le p\).
Only the term quadratic in \(\chi\) uses the whole-space norm
\(\norm{H'}\le20pN\). In particular the possible loss is
at most
\[
       \frac{2p\sqrt b+(\norm{H'}+p)b}{1-b}.
\]
Use \eqref{eq:loss} for \(b\) and \(1-b\ge1/2\), and
\eqref{eq:physical-norm} for \(\norm{H'}\). The loss is bounded by
\[
 4p\sqrt{\frac{p^{-36}}N}+(40pN+2p)\frac{p^{-36}}N
 \le 4p^{-17}+42p^{-35}<p^{-2}.
\]
The factor \(N^{-1}\) in \(b\) cancels the factor \(N\) in
the whole-space norm estimate. We obtain
\(\topval(H_{\rm hard})\ge S_0+\topval(T)-2p^{-2}\).
Together the estimates give an error at most \(3p^{-2}\le
p^{-1}\le\varepsilon\). The weighted graph has \(2m(d+1)\)
vertices and can be listed by generating its module edges and
one flag edge per source edge. Since \(\tau\ge d/(4N)\),
we have \(\sum_i L_i\le4pN/d\). The site weights are at most
\(4pN/d+p\), and \(\abs{S_0}\le(h+1)4pN/d\).
Section~\ref{sec:weights} proves the claimed approximation bounds
for the weights and shift.
\end{proof}

\subsection{Unit weights and promise thresholds}\label{sec:weights}

We first approximate \(\bar E\) and \(\tau\), then round the
weights and implement them by clique substitution. Write
\(q=2m(d+1)\) for the number of vertices of \(G_{\rm w}\).

\emph{Approximating the module energies.}
Bisect \(\mathcal G(E)\) on the odd interval and
\(\mathcal G(E)-2/E\) on the even interval in \eqref{eq:brackets}.
Each interval contains exactly one root, has opposite endpoint
signs, and contains no pole. At a rational midpoint the sign can
be computed exactly. If the midpoint is a root, return it. The
intervals have length less than one, so \(O(1+\log(1/\xi))\)
bisections suffice for absolute error at most \(\xi<1\).
The midpoint denominators gain at most one bit per bisection
after taking a common denominator for the initial endpoints.
In \eqref{eq:green} there are \(O(d)\) rational summands with
binomial coefficients of \(O(d)\) bits. Using the product of the
denominators as a common denominator gives polynomial bit length.
Thus bisection takes time polynomial in the input length and
\(\log(1/\xi)\).

Put \(\tau_0=d/(4N)\) and choose the rational accuracy
\begin{equation}\label{eq:bisection-precision}
 \xi=\min\!\left\{\tau_0/4,\,
          \frac{\varepsilon\tau_0^2}{64p(h+2)(q+1)}\right\}.
\end{equation}
This is inverse polynomial in the size of the hard input.
Take half the sum and half the difference of the even and odd
root approximations to obtain \(\widetilde{\bar E}\) and
\(\widetilde\tau\), respectively. Both have error at most \(\xi\).
In particular \(\widetilde\tau\ge\tau_0/2\). Form
\(\widetilde L_i=t_i/\widetilde\tau\) and
\(\widetilde S_0=\sum_i\widetilde L_i\widetilde{\bar E}\).
Then
\[
 \abs{\widetilde L_i-L_i}
   =\frac{t_i\abs{\widetilde\tau-\tau}}{\tau\widetilde\tau}
   \le \frac{2t_i\xi}{\tau_0^2}.
\]
With \(\abs{\bar E}\le h+1\),
\(\sum_i\widetilde L_i\le2p/\tau_0\), and \(\tau_0<1\),
the scalar error satisfies
\[
 \abs{\widetilde S_0-S_0}
  \le (h+1)\sum_i\abs{\widetilde L_i-L_i}
    +\xi\sum_i\widetilde L_i
  \le\frac{4p(h+2)\xi}{\tau_0^2}\le\varepsilon .
\]
In each site weight \(w_v\), replace \(L_i\) by \(\widetilde L_i\)
to obtain \(\widetilde w_v\). Since \(t_i\le p\) and \(\mu\le1\),
\[
 \abs{\widetilde w_v-w_v}
 \le\frac{2p\xi}{\tau_0^2}\le\frac{\varepsilon}{4q}.
\]
Decreasing \(\xi\) in these error bounds gives any prescribed
inverse-polynomial additive accuracy for the weights or shift.

\emph{Rounding the weights.}
Choose a common integer \(K=\lceil4q/\varepsilon\rceil\).
For a rational approximate site weight \(\widetilde w_v>0\),
use \(k_v=\lceil K\widetilde w_v\rceil\).
Then \(k_v\) is positive and the additional change upon
replacing \(\widetilde w_v\) by \(k_v/K\) is at most \(1/K\).
Each unit site flip has operator norm at most one on the
feasible subspace. The total change in operator norm from
the exact weighted instance to the rounded instance with
weights \(k_v/K\) is at most \(\varepsilon/2\).

For a single site replaced by a clique of \(r\) vertices, the
configuration graph is a star with \(r\) leaves. The adjacency
maps the empty state to the sum of the leaf states, so its matrix
element to the uniform unit vector on the leaves is \(\sqrt r\).
The choice \(r=k^2\) gives weight \(k\). The next lemma extends this
calculation to interacting sites and shows that a maximizing vector
lies in the permutation-invariant subspace.

\begin{lemma}[Exact elimination of integer flip weights]\label{lem:clones}
Given a simple graph \(G_{\rm w}\) and positive integer flip
weights \(k_v\), replace vertex \(v\) by a clique of \(k_v^2\)
vertices. Join every pair of cliques completely whenever
the original vertices conflict. Let \(G_*\) be the resulting
simple graph with unit flip weights. Then
\[
             \topval(A_{G_*})=\topval(A_{G_{\rm w},k}).
\]
\end{lemma}

\begin{proof}
An independent set of \(G_*\) occupies at most one vertex in
each clique. The set \(I\) of occupied cliques is an independent
set of \(G_{\rm w}\). Permuting the vertices of each clique independently preserves
the graph and commutes with \(A_{G_*}\). For a fixed occupied
set \(I\) of cliques, these permutations act transitively on
all ways of choosing one vertex from each clique in \(I\).

A real top eigenvector of a symmetric nonnegative matrix
can be taken nonnegative by replacing any maximizing real
unit vector by its coordinatewise absolute value in the
Rayleigh quotient. Averaging such a vector of \(A_{G_*}\)
over all within-clique permutations gives a nonzero invariant
top eigenvector. The uniform unit vectors \(u_I\) on the choice
orbits are an orthonormal basis of the invariant subspace.

Write \(r_I=\prod_{v\in I} k_v^2\). If \(I'=I\cup\{v\}\) is
legal, each of the \(r_I\) configurations in the first
orbit has \(k_v^2\) single additions to the second, since every
vertex of the new clique is available when \(I'\) is independent. Thus
\[
 \bra{u_{I'}}A_{G_*}\ket{u_I}
      =\frac{r_Ik_v^2}{\sqrt{r_Ir_{I'}}}=k_v.
\]
Removal gives the transpose matrix element. All other entries
are zero because a flip adds or removes exactly one occupied
clique. The restriction to the invariant subspace is therefore
exactly \(A_{G_{\rm w},k}\). Since that subspace contains a top
eigenvector of the full matrix, the largest eigenvalues in the
statement are equal.
\end{proof}

\begin{proof}[Hardness in Theorem~\ref{thm:main}]
Construct \(G_*\) by applying Lemma~\ref{lem:clones} to the
integers \(k_v\), and put \(M=\abs{V(G_*)}\).
Then \(K^{-1}\topval(A_{G_*})\) is the largest eigenvalue of the
rounded weighted instance with weights \(k_v/K\).
There are four errors in comparing this value with
\(\widetilde S_0+\topval(T_{\rm in})\).
\[
\begin{array}{@{}lr@{}}
\text{Preprocessing the source coefficients in \eqref{eq:preprocess}}
  & \varepsilon\\
\text{Simulating the preprocessed Hamiltonian in Proposition~\ref{prop:simulation}}
  & \varepsilon\\
\text{Approximating and rounding the site weights of \(G_{\rm w}\)}
  & \varepsilon/2\\
\text{Replacing the scalar shift \(S_0\) by \(\widetilde S_0\)}
  & \varepsilon
\end{array}
\]
The triangle inequality therefore gives the convenient bound
\[
 \abs{K^{-1}\topval(A_{G_*})
        -\bigl(\widetilde S_0+\topval(T_{\rm in})\bigr)}
      \le 4\varepsilon .
\]
On a YES input the scaled eigenvalue is at least
\(\widetilde S_0+u-4\varepsilon\), and on a NO input it is
at most \(\widetilde S_0+\ell+4\varepsilon\). Allowing for an
error of \(\delta/10>4\varepsilon\) and multiplying by \(K/M\)
gives the following thresholds for \(\topval(A_{G_*})/M\).
\begin{equation}\label{eq:output-thresholds}
 s=\frac K M(\widetilde S_0+\ell+\delta/10),\qquad
 c=\frac K M(\widetilde S_0+u-\delta/10).
\end{equation}
They preserve the two promise cases and obey
\[
 M(c-s)=K\bigl(u-\ell-\delta/5\bigr)
 \ge \frac45 K\delta\ge 1,
\]
using \(u-\ell\ge\delta\) and \(K\ge 4q/\varepsilon=400q/\delta\).

If \(s,c\in[0,1]\), return \((G_*,s,c)\).
If \(s<0\), a promised source input must be YES, since
\(\topval(A_{G_*})/M\ge0\). If \(s\ge0\) and \(c>1\), a
promised source input must be NO, since \(\topval(A_{G_*})/M\le1\).
In these two cases return four isolated vertices and \(K_4\),
respectively, in both cases with thresholds \(s=1/2,\ c=3/4\).
Four isolated vertices give a four-dimensional hypercube of
configurations, with \(\topval(A_G)/4=1\), since each row sums
to four. For \(K_4\) the configurations are the empty set and
the four singletons. Its configuration graph is a four-leaf
star with largest eigenvalue \(2\), so \(\topval(A_G)/4=1/2\).
Both fixed instances meet the required gap \(1/4\).

The site count before eliminating weights is \(q\).
Afterwards the count is \(\sum_v k_v^2\), and the edge list
has at most \(M(M-1)/2\) entries. Both are polynomial in
the source size. In particular, \(\widetilde L_i\le2t_i/\tau_0\),
so \(\widetilde w_v\le 8pN/d+p\) and \(k_v\le K(8pN/d+p)+1\).
All parameters and rational thresholds are deterministically
computable in polynomial time on the hard source family. To make
the reduction total, run the construction for a fixed polynomial
time bound that suffices on the hard source family and return the
fixed NO instance if the bound is exceeded or the input fails to
parse. The construction is therefore a deterministic polynomial-time
many-one reduction. This completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\end{document}